\documentclass[11pt,twoside]{article}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
            linktoc=all,hyperfootnotes=false]{hyperref}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\GK}{\operatorname{GK}}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\R}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\title{The sharpness interval for the Gohberg--Krupnik bound\\
on positive combinations of Riesz projections}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\hypersetup{pdftitle={The sharpness interval for the Gohberg--Krupnik bound on positive combinations of Riesz projections},
pdfauthor={},pdfsubject={Sharp constants in harmonic analysis},
pdfkeywords={Riesz projection, Gohberg--Krupnik bound, Hilbert transform, endpoint asymptotics}}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For $1<p<2$ we determine the ratios $0<\lambda<1$ for which the Gohberg--Krupnik
lower bound equals the norm of $P_++\lambda P_-$ on complex $L^p(\mathbb T)$. Below Goel's
critical exponent $p_0$, these ratios form a single interval $(0,\lambda_*(p)]$,
answering the question in \cite[p.~4]{GoelV5}. We prove strict monotonicity of a
normalized minimum and use Goel's angular lemmas to reduce sharpness to the
positive-axis test alone. A concavity argument gives an analytic proof of the
critical transition. We obtain two terms in the expansion of $1-\lambda_*(p)$
at $p_0$ and a logarithmic expansion of its reciprocal as $p$ decreases to one.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\endgraf
}
\endgroup
\setcounter{tocdepth}{2}
{\small\tableofcontents}

\section{Introduction}
\subsection{Background and motivation}

On the circle $\mathbb T=\mathbb R/(2\pi\mathbb Z)$ with normalized Haar measure, let
$P_+$ retain the Fourier frequencies $n\ge0$ and let $P_-=I-P_+$. For $1<p<\infty$ write
$$
 N_p(\lambda)=\|P_++\lambda P_-\|_{L^p(\mathbb T)\to L^p(\mathbb T)},
$$
where the functions are complex valued. For $1<p<2$ we ask when $N_p(\lambda)$
attains the Gohberg--Krupnik lower bound as $\lambda$ runs from zero to one.
At zero, the projection theorem of Hollenbeck and Verbitsky \cite{HV} gives equality.
At one the operator is the identity. Between these two values the lower bound can
be strict, even for ratios arbitrarily close to one.

To specify the normalization, set $H=-i(P_+-P_-)$. In particular its multiplier
at zero is $-i$. Then
$$
 aI+bH=(a-ib)P_++(a+ib)P_-.
$$
Our operator corresponds to $a=(1+\lambda)/2$ and $b=i(1-\lambda)/2$. The
real-coefficient problem for the Hilbert transform has a different restriction,
$|a-ib|=|a+ib|$. For the usual Hilbert transform, which annihilates
constants on the circle, Hollenbeck, Kalton and Verbitsky
\cite[Section~4]{HKV} determined the sharp constants for real coefficients.
See also Ding, Grafakos and Zhu \cite{DGZ} for a direct proof on the real line.
For complex coefficients the real-line lower
bound of Gohberg and Krupnik \cite{GK} is recorded in \cite[p.~240, (1.8)]{HKV}.
The estimates for real inputs and complex outputs in \cite[Section~5]{HKV}
do not decide equality on complex $L^p$. Wu \cite[Sections~7.3--7.4]{Wu}
gives a variational formula for complex inputs when $b/a$ is purely imaginary.
It expresses the norm in terms of one or two complex points. The question here
is how the equality set varies with the ratio.

A related threshold occurs in the inequalities of Hollenbeck and Verbitsky
\cite{HV10} for $(|P_+f|^r+|P_-f|^r)^{1/r}$. For sharp ranges see
Melentijevi\'c \cite{M24} and Jaguzovi\'c \cite{Jag26}. Recent work of
Eriksson \cite[Theorem~1.4]{Eriksson} and Goel \cite[Theorem~B]{GoelHV}
studies the limiting exponent $r$ for the proposed constant. In that setting
the normalized power mean is pointwise nondecreasing in $r$. For our sum the
relative phase matters, and $|P_+f+\lambda P_-f|$ can decrease or increase
with $\lambda$ even at a fixed point.

Fix $1<p<2$, write $s=\sin(\pi/p)$, $c=-\cos(\pi/p)$, $q=p/2$, and let
$0\le\lambda<1$. In this normalization $C=\GK_p(\lambda)$ is the unique root
greater than one of
\begin{equation}\label{GK}
 (1-\lambda)C=s(C^2-\lambda).
\end{equation}
Indeed the polynomial $sC^2-(1-\lambda)C-s\lambda$ is negative at $C=1$ and has
only one positive root. This is the singular value formula in
\cite[Section~2.1]{GoelV5}. Define
\begin{equation}\label{K}
 K=2(1-\lambda)C s^{p-2}c^{1-q}(C^2+\lambda)^{q-1}.
\end{equation}
For comparison, Goel \cite[Theorem~5.3]{GoelV5} characterized equality
for $0<\lambda<1$ by
the positive-axis test
\begin{equation}\label{test}
 C^p(1+x)^p-(1+\lambda x)^p\ge Kx^q\quad\text{for every }x>0
\end{equation}
together with the local condition
\begin{equation}\label{local}
 \frac{pp'}4s^2+\frac{4\lambda}{(1+\lambda)^2}c^4<1,
 \quad p'=\frac p{p-1}.
\end{equation}
In fact, with $\delta=(1-\lambda)/(1+\lambda)$, \eqref{local} becomes
$\delta^2>s^2(pp'/4-1-c^2)/c^4$. This gives precisely the restriction
$\lambda<\lambda_{\rm loc}(p)$ in \cite[(1.1)]{GoelV5}.

Goel \cite[Theorem~1.1]{GoelV5} found a critical exponent $p_0\approx1.2336026$
such that every ratio
in $(0,1)$ is sharp for $p_0\le p<2$. For $1<p<p_0$ he proved sharpness on an initial
interval and failure near one. He asked whether sharpness can return after
the first failure of \eqref{test}, and whether the local condition is needed
\cite[p.~4]{GoelV5}. The numerical evidence in \cite[Section~6.3]{GoelExp}
suggests a single crossing. Two features of \eqref{test} complicate this
question. Both $C$ and $K$ vary with $\lambda$, and the difference between the
two sides vanishes identically at $\lambda=1$.

\subsection{Main results}
We divide out this degeneracy before taking the minimum. Define
\begin{equation}\label{ratio}
 J_p(\lambda)=\frac1K\min_{x>0}
 \frac{C^p(1+x)^p-(1+\lambda x)^p}{x^q}.
\end{equation}
We denote the limit as $\lambda\uparrow1$ by $\R(p)$. It need not equal
one, even though $N_p(1)=\GK_p(1)=1$.

\begin{theorem}\label{classification}
Let $1<p<2$. The function $J_p$ is strictly decreasing on $[0,1)$ and
$J_p(0)>1$. For $0<\lambda<1$,
$$
 N_p(\lambda)=\GK_p(\lambda)\quad\Longleftrightarrow\quad J_p(\lambda)\ge1.
$$
There is a unique $p_0\in(1,5/4)$ such that $\R(p_0)=1$.
For $1<p<p_0$ the set of sharp ratios in $(0,1)$ is exactly
$(0,\lambda_*(p)]$, where $\lambda_*(p)$ is the unique solution of
$J_p(\lambda)=1$. This endpoint is real analytic in $p$.
For $p_0\le p<2$ every ratio in $(0,1)$ is sharp.
\end{theorem}

Duality and interchange of the projections give the corresponding result for
$p>2$ and for $\lambda>1$. When $p=2$ all ratios are sharp. In particular,
the subcritical interval in Theorem~\ref{classification} concerns ratios
strictly below one. The point $\lambda=1$ is then isolated in the full
positive equality set.

\begin{theorem}\label{ends}
There is an explicit constant $B>0$, given in \eqref{Bstar}, such that for
$\tau=p_0-p\downarrow0$,
\begin{equation}\label{nearcrit}
 1-\lambda_*(p)=B\sqrt{\tau}-\frac{B^2}{2}\tau+O(\tau^{3/2}).
\end{equation}
At the other end of the same interval of exponents,
\begin{equation}\label{secondasym}
 \frac{\pi}{1-\lambda_*(p)}
 =\log\frac1{p-1}+\frac\pi2+\log\frac2\pi
 +O\left((p-1)\log^2\frac1{p-1}\right)
 \quad(p\downarrow1).
\end{equation}
\end{theorem}

The new monotonicity concerns the quotient in \eqref{ratio}. Its logarithmic
derivative reduces to the strict concavity of the hyperbolic tangent.
For the dependence on $p$ we prove that $q^{-1}\log\R(p)$ is strictly concave
as a function of $(2-p)/p$ on $(0,1)$. These two facts give the global
classification. The reduction to \eqref{test} alone follows by applying
Goel's angular argument also when the second variation at contact vanishes
or has the wrong sign. The proof uses Goel's analytic obstacle and angular
results. We derive the positive-ratio criterion in Section~\ref{sec:application}
without invoking \cite[Theorems~1.1, 5.2 and 5.3]{GoelV5} or the interval
computations in \cite[Appendix~B]{GoelV5}.

Goel's reciprocal symmetry \cite[Lemma~5.13]{GoelV5} and his Hessian
calculation \cite[Section~6.5]{GoelExp} already identify the quadratic
behavior at the critical point. We give an explicit coefficient for two
independent parameters, show how it agrees with his calculation, and use
evenness to obtain the second term in \eqref{nearcrit}. The scale in
\eqref{secondasym} comes from the minimum near the opposite end of the
normalized parameter interval.

\subsection{Organization}
Section~\ref{sec:scalar} proves monotonicity and evaluates the quadratic term.
Section~\ref{sec:critical} studies the critical curve and its intersection with
$s=\sin(\pi/p)$. Section~\ref{sec:application} relates the minimum to
\eqref{ratio} and proves Theorem~\ref{classification}. Section~\ref{sec:asym}
proves Theorem~\ref{ends}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item Throughout the proofs $1<p<2$, $q=p/2$ and $\eps=p-1$. In the scalar
problem $0<s<1$ is independent of $p$ and $c=\sqrt{1-s^2}$.
We write $s(p)=\sin(\pi/p)$ for the specialization.
\item We write $f\sim g$ if $f/g\to1$. Unless otherwise specified, remainders
in local expansions are uniform on compact subsets of the open parameter
ranges. All logarithms are natural.
\end{itemize}

\section{A normalized minimum}\label{sec:scalar}
\subsection{The derivative at the minimizer}
For $0<u\le1$ set $A=\sqrt{1-c^2u^2}$, $X=1+u$ and $Y=A+suv$. Define
\begin{equation}\label{min}
 F(u,v)=\frac{X^p-Y^p}{uX^q(1-v^2)^q},
 \quad \M_{p,s}(u)=\min_{-1<v<1}F(u,v).
\end{equation}
At $u=0$ use $F(0,v)=p(1-sv)/(1-v^2)^q$. The level to which we compare
the minimum is
\begin{equation}\label{level}
 L_{p,s}=2^{1-q}s^{p-1}c^{1-q}.
\end{equation}

\begin{theorem}\label{thm}
For $0\le u\le1$ the minimum is attained at a unique $v(u)\in(0,1)$.
Both $v(u)$ and $\M_{p,s}(u)$ are jointly continuous in $(p,s,u)$
and real analytic for $0<u<1$. Moreover,
$\partial_u\M_{p,s}(u)>0$ for $0<u<1$. At zero,
\begin{equation}\label{vzero}
 v_0=v(0)=\frac{2s}{p+\sqrt{p^2-4(p-1)s^2}},
 \quad \M_{p,s}(0)=\frac{p(1-sv_0)}{(1-v_0^2)^q}.
\end{equation}
\end{theorem}

\begin{proof}
Since $A^2-s^2u^2=1-u^2$ and $A+su<X$ for $u>0$, we have $0<Y<X$
on the open $v$-interval. The function $(X^p-Y^p)/(uX^q)$ extends
continuously to the closed square $0\le u\le1$, $-1\le v\le1$,
with value $p(1-sv)$ at $u=0$. It is strictly positive there.
On compact parameter sets it has a uniform positive lower bound.
Comparison with $F(u,0)$ therefore confines the minimizers to a compact
subinterval of $(-1,1)$. Comparing $v$ and $-v$ and using $F_v(u,0)<0$
shows that every minimizer is positive.

For $u>0$ and $0<v<1$ write $Z=A+su/v$. The stationary equation is
\begin{equation}\label{stationary}
 v(X^p-Y^p)=su(1-v^2)Y^{p-1},
 \quad\text{or equivalently}\quad X^p=Y^{p-1}Z.
\end{equation}
The derivative of $Y^{p-1}Z$ with respect to $v$ has the sign of
$$
 (p-1)Zv^2-Y=A((p-1)v^2-1)+su(p-2)v<0.
$$
Thus the stationary point is unique and depends analytically on the
parameters in the interior. At zero the sign of $F_v(0,v)$ is the sign of
$pv-s(1+\eps v^2)$. This polynomial increases on $[0,1]$ and has the
root in \eqref{vzero}. Compactness and uniqueness give joint continuity
of both the minimizer and the minimum.

For the derivative, evaluate all quantities at $v=v(u)$ and set
$$
 r=Y/X,\quad t=-q\log r,\quad b=\frac{1-q}{q},\quad
 U=\tanh(bt),\quad V=\tanh t .
$$
We prove the identity
\begin{equation}\label{derivative}
 u\frac{d}{du}\log \M_{p,s}(u)
 =q\left(\frac{U}{V(1-uU)}-b\right).
\end{equation}
At a stationary point we may differentiate $F$ with $v$ fixed.
Since $uY_u=Y-1/A$ and $uX_u=X-1$, we obtain
$$
 \frac{u}{p}\partial_u(X^p-Y^p)
 =X^p-Y^p-X^{p-1}+Y^{p-1}/A .
$$
Set $B_1=1+(1-q)u$ and $z=r^p$. After subtracting the logarithmic
derivative of $uX^q$ this gives
$$
 Xu\frac{d}{du}\log\M_{p,s}(u)
 =\frac{p r^{p-1}/A-B_1-(p-B_1)z}{1-z}.
$$
By \eqref{stationary}, $Z=Xr^{1-p}$. Expanding
$(Xr-A)(Xr^{1-p}-A)=s^2u^2$ and using $A^2-s^2u^2=1-u^2$ yields
\begin{equation}\label{A}
 A=X\frac{w+k}{r+r^{1-p}},
 \quad w=r^{2-p},\quad k=\frac{1-u}{1+u}.
\end{equation}
Now $p r^{p-1}/A=q(1+k)(1+z)/(w+k)$ and $B_1=q+(1-q)X$.
Consequently
$$
 u\frac{d}{du}\log\M_{p,s}(u)
 =q\left(\frac{(1-w)(1+z)(1+k)}{2(w+k)(1-z)}-b\right).
$$
Here $z=e^{-2t}$, $w=e^{-2bt}$ and
$2(w+k)/(1+k)=(1+w)(1-uU)$, proving \eqref{derivative}.
Since $0<b<1$ and $t>0$, strict concavity of $\tanh$ gives $U>bV$.
Together with $0<1-uU<1$ this proves strict positivity.
\end{proof}

\subsection{Symmetry and the quadratic term}

\begin{proposition}\label{quadratic}
The minimum extends to an even real analytic function near zero.
With $h=sv_0$, define
\begin{equation}\label{coeff}
 \A(p,s)=\frac{(1-\eps)(1-h)(3-\eps-2\eps h)}{24}>0.
\end{equation}
Then
\begin{equation}\label{quad}
 \frac{\M_{p,s}(u)}{\M_{p,s}(0)}=1+\A(p,s)u^2+O(u^4),
 \quad v(u)=v_0-\frac{s}{2}(1-v_0^2)u+O(u^2).
\end{equation}
\end{proposition}
\begin{proof}
The singularity of $F$ at $u=0$ is removable analytically near $v_0$, and
$$
 F_{vv}(0,v_0)=p(1-v_0^2)^{-q-1}(p-2\eps h)>0.
$$
The implicit function theorem therefore gives a real analytic stationary
branch through $(0,v_0)$, which agrees with the minimizer for small $u>0$.

Use the same formula for $F$ when $-1<u<0$. Both bases remain positive
since $A^2-s^2u^2=1-u^2>0$. For $|u|<1$ consider the change of variable
$$
 \widetilde v=\frac{Av+su}{A+suv}.
$$
Its $v$-derivative is $(1-u^2)/Y^2>0$ and its inverse on $(-1,1)$ is
obtained by replacing $u$ by $-u$. Direct multiplication gives
$$
 A-su\widetilde v=\frac{1-u^2}{Y},
 \quad 1-\widetilde v^2=\frac{(1-u^2)(1-v^2)}{Y^2}.
$$
Thus $F(-u,\widetilde v)=F(u,v)$ because $p=2q$. By uniqueness of
the local stationary branch, $v(-u)=\widetilde v$ when $v=v(u)$.
This proves evenness of the minimum. Differentiation at zero gives
$-v'(0)=v'(0)+s(1-v_0^2)$.

Also $r(-u)=1/r(u)$, so $t$ is odd and
$t=q(1-h)u+O(u^3)$. In \eqref{derivative} use
$$
 \frac{U}{V}=b+\frac{b(1-b^2)}3 t^2+O(t^4),
 \quad \frac1{1-uU}=1+but+O(u^4).
$$
The coefficient of $u^2$ in $u(d/du)\log\M_{p,s}(u)$ is
$$
 qb\left(\frac{(1-b^2)q^2(1-h)^2}{3}+bq(1-h)\right)
 =2\A(p,s),
$$
where $bq=(1-\eps)/2$ and $(1-b^2)q^2=\eps$. Integrating gives
\eqref{quad}. Positivity follows from $3-\eps-2\eps h>3(1-\eps)$.
The implicit function theorem with parameters gives local uniformity.
\end{proof}

\section{The critical exponent}\label{sec:critical}
\subsection{The critical curve for independent parameters}
Define
$$
 R(p,s)=\frac{\M_{p,s}(0)}{L_{p,s}},
 \quad \R(p)=R(p,s(p)).
$$
The identification with the limit of \eqref{ratio} is made in
Proposition~\ref{normal} below.

\begin{proposition}\label{scrit}
For fixed $p$, $R(p,s)$ decreases strictly from infinity to zero as $s$
increases from zero to one. Hence $R(p,s)=1$ defines a unique analytic curve
$s=s_{\rm c}(p)$. For $s>s_{\rm c}(p)$ sufficiently close to this curve,
$\M_{p,s}(u)=L_{p,s}$ has exactly one solution in $(0,1)$, and
$$
 u_*(p,s)\sim
 \left(\frac{-\partial_s\log R(p,s_{\rm c}(p))}
 {\A(p,s_{\rm c}(p))}\right)^{1/2}\sqrt{s-s_{\rm c}(p)}.
$$
\end{proposition}
\begin{proof}
At $v=v_0$ stationarity gives
$$
 s=\frac{pv}{1+\eps v^2},\quad
 1-sv=\frac{1-v^2}{1+\eps v^2},\quad
 c^2=\frac{(1-v^2)(1-\eps^2v^2)}{(1+\eps v^2)^2}.
$$
Differentiating at the minimizer yields
$$
 \partial_s\log R=-\frac{v}{1-sv}-\frac{\eps}{s}+(1-q)\frac{s}{c^2}.
$$
The ratio of the last term to $v/(1-sv)$ is
$(1-\eps^2)/(2(1-\eps^2v^2))\le1/2$. This proves strict negativity.
At $s=0$ the limiting numerator is $p$ and the denominator tends to zero.
As $s\uparrow1$, $v\uparrow1$ and the displayed identities show that
$R$ is a positive continuous factor with a finite nonzero limit times
$(1-v^2)^{(1-q)/2}$. The implicit function theorem gives the curve.

On the curve, strict increase gives $\M_{p,s}(1)>L_{p,s}$. This persists
nearby, whereas $\M_{p,s}(0)<L_{p,s}$ on the indicated side.
For the expansion use $y=u^2$. By Proposition~\ref{quadratic},
$\log(\M_{p,s}(\sqrt y)/L_{p,s})$ extends analytically across $y=0$
and has $y$-derivative $\A(p,s)$ there. Implicit differentiation gives
the asserted coefficient of $s-s_{\rm c}(p)$ in $u_*^2$.
\end{proof}

\subsection{Concavity along the trigonometric curve}
Along $s=s(p)$ the two parameters vary together. We use $b=(2-p)/p$,
so $q=1/(1+b)$. Write $\alpha=\pi/2$. In this subsection
$s=\cos(\alpha b)$ and $c=\sin(\alpha b)$.

\begin{theorem}\label{transverse}
The function
$$
 \mathcal H(b)=(1+b)\log\R\left(\frac{2}{1+b}\right)
$$
is strictly concave on $(0,1)$. It extends continuously with
$\mathcal H(0)=0$ and $\mathcal H(1)=-\log2$. There is exactly one
$p_0\in(1,2)$ with $\R(p_0)=1$. It satisfies $p_0<5/4$ and
$\R'(p_0)>0$. Moreover $\R(p)<1$ for $p<p_0$ and $\R(p)>1$ for $p>p_0$.
\end{theorem}

\begin{proof}
Change variables in the minimum at zero by $1-sv=c e^{-x}$. Then
$$
 1-v^2=\frac{2c e^{-x}}{s^2}(1-c\cosh x).
$$
The interval $-1<v<1$ corresponds bijectively to $c\cosh x<1$. In fact,
using $p=2q$ and $1-q=bq$, we have
$$
 \frac{F(0,v)}{L_{p,s}}=\frac{s}{1+b}\,
 \frac{e^{-bqx}}{(1-c\cosh x)^q}.
$$
Taking the logarithm and dividing by $q$ gives
\begin{equation}\label{entropy}
 \mathcal H(b)=\min_{c\cosh x<1}G(b,x),
 \quad G(b,x)=(1+b)\log\frac{s}{1+b}-bx-\log(1-c\cosh x).
\end{equation}
For fixed $b\in(0,1)$ the function $G$ tends to infinity at both
ends of its domain in $x$. Its minimizer $x=x(b)$ satisfies
$$
 b=\frac{c\sinh x}{1-c\cosh x},\quad
 G_{xx}=\frac{c\cosh x-c^2}{(1-c\cosh x)^2}>0.
$$
Thus the minimizer is unique and positive. Since $G_{xx}>0$ and the
condition $c\cosh x<1$ is open in $(b,x)$, the implicit function theorem
gives a real analytic branch throughout $0<b<1$.
Let $D=\sqrt{c^2+b^2s^2}$ and $\ell_0=1-c\cosh x(b)$. The stationary
equation gives $(1-\ell_0)^2-b^2\ell_0^2=c^2$. The larger root
$(1+D)/(1-b^2)$ exceeds one, so the root in $(0,1)$ is
\begin{equation}\label{ell}
 \ell_0=\frac{1-D}{1-b^2}=\frac{s^2}{1+D},\quad c\sinh x=b\ell_0.
\end{equation}
As $b\downarrow0$ we have $\ell_0\to1$ and
$\sinh x=b\ell_0/c\to1/\alpha$. Hence \eqref{entropy} gives
$\mathcal H(0)=0$. As $b\uparrow1$, we have $p\downarrow1$,
$s\sim\pi(p-1)$, $s^{p-1}\to1$ and $v_0\to0$. Thus $\R(p)\to1/\sqrt2$
and $\mathcal H(b)\to-\log2$.

We estimate the second derivative before minimizing. At the stationary
point, first differentiating with $x$ fixed and then using \eqref{ell}, we find
\begin{equation}\label{second}
\begin{aligned}
 G_{bb}
 &=-\frac{2\alpha c}{s}-\frac{(1+b)\alpha^2}{s^2}-\frac1{1+b}
   +\alpha^2\frac{\cosh^2x-c\cosh x}{\ell_0^2}\\
 &=\frac{\alpha^2(D-b)}{s^2}-\frac{2\alpha c}{s}
   +\frac{\alpha^2 b^2}{c^2}-\frac1{1+b}.
\end{aligned}
\end{equation}
Indeed $\cosh^2x-c\cosh x=\ell_0+\sinh^2x
=\ell_0+b^2\ell_0^2/c^2$ and $1/\ell_0=(1+D)/s^2$.
We use the elementary estimate
\begin{equation}\label{D}
 D-b\le\frac34 sc .
\end{equation}
Squaring the equivalent inequality $D\le b+3sc/4$ reduces it to
$$
 E:=\frac32 b\cot(\alpha b)+\frac9{16}s^2-1+b^2\ge0 .
$$
If $b\le14/25$, the bounds $c\le\alpha b$, $s\ge1-\alpha^2b^2/2$
and $s^2\ge1-\alpha^2b^2$ give
$$
 E\ge\frac{3}{2\alpha}-\frac7{16}
 -\left(\frac{3\alpha}4+\frac{9\alpha^2}{16}-1\right)b^2>0.
$$
If $b\ge14/25$, use $\cot(\alpha b)=\tan(\alpha(1-b))\ge\alpha(1-b)$
and $s\ge1-b$ by concavity of the sine. Then
$$
 E\ge(1-b)\left[\left(\frac{3\alpha}2-\frac{25}{16}\right)b-\frac7{16}\right]>0.
$$
For the first bound the right side decreases with $b$ and $\alpha$.
At $b=14/25$ and $\alpha=11/7$ it equals $2799/110000$.
For the second bound the bracket increases with $b$ and $\alpha$.
At $b=14/25$ and $\alpha=157/100$ it equals $63/10000$.
Thus $157/100<\alpha<11/7$ suffices for both signs.

Since $(\alpha b)^2/c^2=(\alpha b)^2(1+\cot^2(\alpha b))
\le1+(\alpha b)^2$ and $1-1/(1+b)\le b$, \eqref{second} and \eqref{D} imply
$$
 G_{bb}\le-\alpha(2-3\alpha/4)\tan(\alpha b)+b+\alpha^2 b^2.
$$
Integrating $\tan' t=1+\tan^2t\ge1+t^2$ on $(0,\pi/2)$ gives
$\tan t\ge t+t^3/3$. Since
$\alpha^2(2-3\alpha/4)>(157/100)^2(2-33/28)>2$, it follows that
$$
 G_{bb}<-b\left(1-\alpha^2 b+\frac23\alpha^2 b^2\right)<0.
$$
The quadratic has negative discriminant since $\alpha^2<8/3$.
Differentiating $G_x(b,x(b))=0$ and using $\mathcal H'(b)=G_b(b,x(b))$
now gives
$$
 x'(b)=-G_{bx}/G_{xx},\quad
 \mathcal H''(b)=G_{bb}-G_{bx}^2/G_{xx}<0.
$$

To locate the crossing it suffices to check $\R(5/4)>1$.
Here $s=\sqrt{(5-\sqrt5)/8}$ and $c=(1+\sqrt5)/4$. The bounds
$2.236<\sqrt5<2.2361$ give $0.5877<s<0.588$, $c<0.810$.
For $P(v)=pv-s(1+\eps v^2)$ these bounds give
$P(0.499)<-0.0005$ and $P(0.5)>1/4000$. Hence $0.499<v_0<0.5$,
$1-sv_0>0.706$, $1-v_0^2<0.751$ and
$$
 \M_{p,s}(0)^8>\frac{((5/4)\cdot0.706)^8}{0.751^5}>1.53,
 \quad L_{p,s}^8<8(0.588)^2(0.810)^3<1.48 .
$$
All decimals in these comparisons are terminating rationals.
Consequently $\mathcal H(3/5)>0$. Concavity and $\mathcal H(0)=0$
give positivity on $(0,3/5]$. Since $\mathcal H(1)<0$, there is a zero
$b_0\in(3/5,1)$, and at any such zero
$$
 \mathcal H'(b_0)\le-\frac{\mathcal H(3/5)}{b_0-3/5}<0 .
$$
Strict concavity precludes another zero to its right. Now
$p_0=2/(1+b_0)<5/4$, and $\log\R(p)=q\mathcal H(2/p-1)$ gives
$\R'(p_0)=-\mathcal H'(b_0)/p_0>0$. The signs follow since $2/p-1$
decreases with $p$.
\end{proof}

\begin{corollary}\label{small}
The function $\R$ is strictly increasing on $1<p\le14/11$.
\end{corollary}
\begin{proof}
At the minimizer in \eqref{entropy}, \eqref{ell} gives
$$
 \mathcal H'(b)=\log\frac{s}{1+b}-1-x+\alpha\frac{D-bc^2}{cs}
 \le\log\frac{s}{1+b}-1+\frac{3\alpha}4+\alpha b\frac{s}{c}
$$
by \eqref{D}. At $b=4/7$, the cosine series through degree four at
$2\pi/7$ gives $s<5/8$, so $c>39/50$. Hence
$$
 \mathcal H'(4/7)
 < -\frac9{10}-1+\frac{33}{28}
   +\frac{11}{7}\frac47\frac{5/8}{39/50}=-\frac{73}{38220}<0.
$$
Here $\log(88/35)>9/10$ follows from
$\log(88/35)>2(z+z^3/3)$ with $z=53/123$.
For $b\ge4/7$, concavity and $\mathcal H(0)=0$ give
$b\mathcal H'(b)\le\mathcal H(b)$. Thus
$(1+b)^2(d/db)(\mathcal H(b)/(1+b))\le\mathcal H'(b)<0$.
This gives the stated range in $p$.
\end{proof}

\section{From the positive axis to the operator norm}\label{sec:application}
\subsection{Normalization of the test}

\begin{proposition}\label{normal}
For $0\le\lambda<1$, set
$$
 \delta=\frac{1-\lambda}{1+\lambda},\quad
 D=\sqrt{1+c^2\delta^2/s^2},\quad
 u=\frac{\delta}{sD},\quad s=s(p),\quad L_p=L_{p,s(p)}.
$$
Then
\begin{equation}\label{Mtest}
 J_p(\lambda)=\frac{\M_{p,s}(u)}{L_p}.
\end{equation}
In particular $J_p$ is strictly decreasing, with limit $\R(p)$ as
$\lambda\uparrow1$.
\end{proposition}
\begin{proof}
For $B_0=(1+\delta)C$, equation \eqref{GK} gives
$B_0^2-2(\delta/s)B_0-(1-\delta^2)=0$. Hence
$$
 B_0=D+\delta/s=D(1+u),\quad B_0^2+1-\delta^2=2DB_0,\quad
 1/D=\sqrt{1-c^2u^2}.
$$
The substitution $v=(1-x)/(1+x)$ maps $x>0$ bijectively onto $(-1,1)$ and
satisfies
$$
 \frac{1+\lambda x}{1+x}=\frac{1+\delta v}{1+\delta},
 \quad \frac{x}{(1+x)^2}=\frac{1-v^2}{4}.
$$
Using $\delta=sDu$ in the numerator of \eqref{ratio} and
$C^2+\lambda=2DB_0/(1+\delta)^2$ in \eqref{K}, we obtain
$$
 \frac{C^p(1+x)^p-(1+\lambda x)^p}{x^q}=P F(u,v),
 \quad K=P L_p,\quad
 P=\frac{4^qD^p u(1+u)^q}{(1+\delta)^p}.
$$
The common factor is positive. Lastly,
$u=\delta/\sqrt{s^2+c^2\delta^2}$ increases strictly from zero to one
as $\delta$ increases from zero to one. The result follows from
Theorem~\ref{thm}.
\end{proof}

The near-one function used by Goel \cite[Section~1]{GoelV5} is
$$
 \Omega(p)=\min_{0<t<1}
 \frac{p((1-s)/(2s)+t)}{(t(1-t))^q}-2^qs^{p-2}c^{1-q}.
$$
The change $t=(1-v)/2$ gives the exact relation
\begin{equation}\label{omega}
 \Omega(p)=\frac{2^{p-1}}s L_p(\R(p)-1).
\end{equation}
Thus the zero in Theorem~\ref{transverse} agrees with Goel's definition
of the critical exponent in \cite[Section~1]{GoelV5}. Its existence,
uniqueness and transversality follow here from Theorem~\ref{transverse}.
The numerical value quoted in the introduction is for orientation only.

\subsection{The angular reduction}
We record precisely the analytic results from Goel that we need. For a
complex number $z$ let $\operatorname{Re}z^q=|z|^q\cos(q\arg z)$ with
$|\arg z|\le\pi$, and take its value at zero to be zero. Write
$$
 D_C(z)=C^p|1+z|^p-|1+\lambda z|^p-K\operatorname{Re}z^q .
$$
For $1<p<2$, $0\le\lambda<1$ and $C,K$ as in \eqref{GK}--\eqref{K},
Goel's obstacle theorem \cite[Proposition~4.2]{GoelV5} gives
\begin{equation}\label{obstacle}
 N_p(\lambda)=C\quad\Longleftrightarrow\quad D_C(z)\ge0
 \quad\text{for all }z\in\mathbb C.
\end{equation}
Goel's proof of \eqref{obstacle} uses the homogeneous minorant criterion,
the chord inequality and the contact calculation
\cite[Theorem~2.2, Lemmas~2.3 and 4.1, Section~4.1]{GoelV5}.
At $\lambda=0$, \cite[Lemma~5.9 and Proposition~5.12]{GoelV5}
give $D_C(z)>0$ except at two
points of argument $\pm\pi/p$. In particular $D_C(x)>0$ for $x>0$.
Since the minimum in \eqref{ratio} is attained by
Proposition~\ref{normal} and $K>0$, this gives $J_p(0)>1$.

\begin{lemma}\label{axis}
Let $1<p<2$ and $0<\lambda<1$. With $C$ and $K$ given by
\eqref{GK} and \eqref{K}, the positive-axis test \eqref{test} implies
the strict inequality \eqref{local} and $D_C\ge0$ on $\mathbb C$.
\end{lemma}

\begin{proof}
We use the critical curve in \cite[Sections~5.1--5.3]{GoelV5}.
For $0<\theta<\pi$, set $z_\theta=r_\theta e^{-i\theta}$, where
$r_\theta$ is the root in $(0,1)$ of
$$
 (1+\lambda)r_\theta\sin(q\theta)
 =(1+\lambda r_\theta^2)\sin((1-q)\theta).
$$
Write $\omega=(1-q)\theta$. Since
$\sin(q\theta)-\sin\omega=2\cos(\theta/2)\sin((2q-1)\theta/2)>0$,
the difference of the two sides increases strictly in $r_\theta$ on
$[0,1]$ and changes sign there. After division by $\theta$ the equation
extends continuously to zero. Its limiting equation
$(1+\lambda)q r_0=(1-q)(1+\lambda r_0^2)$ also has a unique root in
$[0,1]$, with $0<r_0<1$. Thus $r_\theta\to r_0$ as $\theta\downarrow0$.
Write
$$
 \Lambda(\theta)=\frac{D_C(z_\theta)}{|1+z_\theta|^p},\quad
 \theta_0=\frac{\pi}{p}.
$$
In the notation of \cite[(5.5), (5.7)]{GoelV5}, set
$$
 K_f(\theta)=
 \frac{2(1-\lambda)^2\sin\theta\,r_\theta^{2-q}
 |1+\lambda z_\theta|^{2q-2}}
 {2r_\theta\sin(q\theta)-(1+r_\theta^2)\sin\omega}.
$$
By the defining equation for $r_\theta$, the denominator equals
$(1-\lambda)r_\theta(\sin(q\theta)-r_\theta\sin\omega)>0$.
Goel's derivative and contact identities
\cite[(5.8) and Lemma~5.5]{GoelV5} give a positive function $a(\theta)$ with
\begin{equation}\label{angular}
 \Lambda'(\theta)=a(\theta)(K-K_f(\theta)),\quad
 \Lambda(\theta_0)=0,\quad K_f(\theta_0)=K .
\end{equation}
Let $m=q/(1-q)>1$. For all $0<\theta<\pi$ we have
$0<\omega<\pi/(m+1)$ and $m\omega=q\theta$.
By \cite[Lemma~5.8]{GoelV5}, $K_f'(\theta)$ has the sign of
\begin{equation}\label{shape}
 \frac{4(m^2-1)\lambda}{(1+\lambda)^2}-\Psi_m(\omega),
 \quad \Psi_m(\omega)=
 \frac{m^2\sin^2\omega-\sin^2(m\omega)}{\sin^4\omega},
\end{equation}
where the sign comparison includes equality.

If $m\ge2$, then $0<2\omega\le m\omega<\pi$. Since $\sin t/t$ decreases
on $(0,\pi)$, we have
$$
 0<\sin(m\omega)\le\frac{m}{2}\sin(2\omega)=m\sin\omega\cos\omega.
$$
Consequently $\Psi_m(\omega)\ge m^2$ and $K_f'(\theta)<0$, since
$4\lambda/(1+\lambda)^2<1$.

If $1<m<2$, then $\Psi_m$ increases strictly on $(0,\pi/2)$
by \cite[Lemma~5.11]{GoelV5}. To recall the sign argument, set
$t=\sin^2\omega$ and $Y(t)=\cos(2m\omega)$. This is analytic near
$t=0$ by evenness in $\omega$. The equation
$t(1-t)Y''+(1/2-t)Y'+m^2Y=0$ gives the coefficients of
$Y(t)=\sum_{n\ge0}y_nt^n$ as
$$
 y_0=1,\quad y_{n+1}=\frac{n^2-m^2}{(n+1)(n+1/2)}y_n .
$$
The series converges for $|t|<1$ by the ratio test and agrees with $Y$
on $0<t<1$ by analyticity. We have $y_1=-2m^2$ and $y_n>0$ for $n\ge2$.
Thus $\Psi_m(\omega)=\frac12\sum_{n\ge2}y_nt^{n-2}$ is strictly increasing.

Suppose now that $K_f'(\theta_0)\ge0$. The first case excludes $m\ge2$.
In the second case the expression in \eqref{shape} is strictly decreasing
in $\theta$. Hence $K_f'(\theta)>0$ for every $0<\theta<\theta_0$,
even if $K_f'(\theta_0)=0$. It follows that $K_f(\theta)<K$ on that
interval. By \eqref{angular}, $\Lambda$ is strictly increasing there, so
$$
 \frac{D_C(r_0)}{(1+r_0)^p}=\Lambda(0+)<\Lambda(\theta_0)=0.
$$
This contradicts \eqref{test} at the single positive point $r_0$.
Hence $K_f'(\theta_0)<0$. Since $\sin((1-q)\theta_0)=c$,
$\sin(q\theta_0)=1$ and $m^2/(m^2-1)=pp'/4$, we have
$$
 \frac{\Psi_m((1-q)\theta_0)}{m^2-1}
 =\frac{1-(pp'/4)s^2}{c^4}.
$$
Thus strict negativity gives exactly \eqref{local}, including exclusion of
the equality case.

We finish the reduction as in the sufficiency argument of
\cite[Section~5.5]{GoelV5}. By the two cases above and $K_f'(\theta_0)<0$,
$K_f$ either decreases throughout or increases up to a single maximum
strictly before $\theta_0$ and then decreases. In particular $K_f<K$
to the right of $\theta_0$. To the left, $K_f>K$ near $\theta_0$ and
$K_f-K$ has at most one zero, at which its sign changes from negative
to positive. By \eqref{angular}, $\Lambda$ increases on $(\theta_0,\pi)$
and has no interior minimum on $(0,\theta_0)$. Since \eqref{test} gives
$\Lambda(0+)\ge0$, we obtain
$$
 \Lambda(\theta)\ge\min\{\Lambda(0+),\Lambda(\theta_0)\}=0.
$$
For $z\ne-1$ let $w=(1+\lambda z)/(1+z)$ and define
$$
 \Phi(w)=(1-\lambda)^p(C^p-|w|^p)
 -K\operatorname{Re}\left[((w-\lambda)(1-\overline w))^q\right].
$$
Since $(w-\lambda)(1-\overline w)=(1-\lambda)^2\overline z/|1+z|^2$,
we have $\Phi(w)=(1-\lambda)^pD_C(z)/|1+z|^p$.
As $0<r_0<1$, the limiting radius satisfies
$$
 \sqrt\lambda<\frac{1+\lambda}2<
 \rho_0:=\frac{1+\lambda r_0}{1+r_0}<1.
$$
The circle minimum in \cite[Lemma~5.4, consequences (E2)--(E3)]{GoelV5}
is attained, for $|w|=\rho>\rho_0$, at the image of a point $z_\theta$.
Its value is $(1-\lambda)^p\Lambda(\theta)\ge0$.
For $\sqrt\lambda\le\rho\le\rho_0$ the minimum is at $w=\rho$,
which corresponds to $z=(1-\rho)/(\rho-\lambda)>0$.
This part is covered by \eqref{test}. Thus $\Phi(w)\ge0$ for
$|w|\ge\sqrt\lambda$. The identity
$$
 |1+\lambda z|^2-\lambda|1+z|^2=(1-\lambda)(1-\lambda|z|^2)
$$
gives $D_C(z)\ge0$ for $|z|\le1/\sqrt\lambda$, first for $z\ne-1$
and then at $-1$ by continuity. Finally, if $|z|>1/\sqrt\lambda$,
then $z'=1/(\lambda\overline z)$ satisfies $|z'|<1/\sqrt\lambda$.
The inversion identity of \cite[Lemma~5.6]{GoelV5} gives
$$
 D_C(z)-\lambda^q|z|^pD_C(z')
 =(C^p+\lambda^q)\left(|1+z|^p-\lambda^{-q}|1+\lambda z|^p\right)>0
$$
by the preceding identity. Hence $D_C(z)>0$ also in this region.
\end{proof}

\subsection{Proof of the interval theorem}
\begin{proof}[Proof of Theorem~\ref{classification}]
Necessity of \eqref{test} follows by restricting \eqref{obstacle} to $z>0$.
Lemma~\ref{axis} proves sufficiency. By Proposition~\ref{normal},
$J_p$ decreases strictly from a value greater than one to $\R(p)$.
If $p<p_0$, Theorem~\ref{transverse} gives $\R(p)<1$, so the equation
$J_p(\lambda)=1$ has exactly one solution. The derivative in $\lambda$
is strictly negative there by \eqref{derivative} and $du/d\lambda<0$.
Analyticity of the minimizer and the implicit function theorem give
analyticity of $\lambda_*(p)$. If $p\ge p_0$, strict decrease gives
$J_p(\lambda)>\R(p)\ge1$ for all $\lambda<1$ in the stated range.

For real $\lambda$ the multiplier is its own adjoint under the
$L^p$--$L^{p'}$ pairing. The isometry $Uf(e^{it})=e^{-it}f(e^{-it})$
interchanges the projections since it sends frequency $n$ to $-n-1$.
Thus $N_p(\lambda)=N_{p'}(\lambda)=\lambda N_p(1/\lambda)$ for
$\lambda>0$. The same identities for the bound follow from its singular
value formula \cite[Section~2.1]{GoelV5}. At $p=2$ both sides equal
$\max(1,\lambda)$ by orthogonality.
\end{proof}

\section{Endpoint asymptotics}\label{sec:asym}
\subsection{The expansion at the critical exponent}
\begin{proof}[Proof of \eqref{nearcrit}]
Set $s_0=s(p_0)$ and define
\begin{equation}\label{Bstar}
 d=(\log\R)'(p_0),\quad a_0=\A(p_0,s_0),\quad
 B=2s_0\sqrt{d/a_0}.
\end{equation}
Both $d$ and $a_0$ are positive by Theorem~\ref{transverse} and
Proposition~\ref{quadratic}. To evaluate $d$, one may use
$d=-\mathcal H'(b_0)/(2q_0)$ with $q_0=p_0/2$, $b_0=2/p_0-1$,
and the derivative in Corollary~\ref{small}.

By the even analytic extension in Proposition~\ref{quadratic}, the function
$$
 (p,y)\longmapsto
 \log\frac{\M_{p,s(p)}(\sqrt y)}{L_p}
$$
extends analytically to a neighborhood of $(p_0,0)$, where its partial
derivatives are $d$ and $a_0$, respectively. Its zero there defines
$y=(d/a_0)\tau+O(\tau^2)$ for $\tau=p_0-p$. For $\tau>0$ small this
zero is positive, so by uniqueness it equals $u_*(p)^2$, where $u_*(p)$
corresponds to $\lambda_*(p)$ in Proposition~\ref{normal}. Hence
$$
 u_*(p)=\sqrt{d/a_0}\sqrt\tau+O(\tau^{3/2}),\quad
 \delta_*=\frac{s(p)u_*}{\sqrt{1-c^2u_*^2}}
 =\frac B2\sqrt\tau+O(\tau^{3/2}).
$$
The identity $1-\lambda_*=2\delta_* /(1+\delta_*)$ proves \eqref{nearcrit}.
\end{proof}

For comparison with \cite[Sections~5.6 and 6.5]{GoelExp}, fix $p=p_0$,
write $\eta=1-\lambda$ and take $t=x/(1+x)=(1-v)/2$. By
Proposition~\ref{normal}, Goel's function is
$g(\eta,t)=(K/\eta)(F(u,1-2t)/L_{p_0}-1)$. Here
$u=\eta/(2s_0)+O(\eta^2)$ and $K/\eta=2^{p_0-1}L_{p_0}/s_0+O(\eta)$
by \eqref{GK}--\eqref{K}, so $g$ extends analytically to $\eta=0$
near $t_0=(1-v_0)/2$. Its minimizer $t(\eta)=(1-v(u))/2$ satisfies
$g_{tt}(0,t_0)>0$ by the proof of Proposition~\ref{quadratic}.
By \eqref{quad} and differentiation of $g_t(\eta,t(\eta))=0$,
the quadratic coefficient of $\min_t g=K(J_{p_0}(\lambda)-1)/\eta$
is half the Schur complement of the $tt$ entry of the Hessian,
$$
 \frac{2^{p_0-3}L_{p_0}a_0}{s_0^3}
 =\frac12\left(g_{\eta\eta}-\frac{g_{\eta t}^2}{g_{tt}}\right)
 \quad\text{at }(\eta,t)=(0,t_0).
$$

\subsection{The logarithmic law near one}
\begin{proof}[Proof of \eqref{secondasym}]
Let $\ell=\log(1/\eps)$, where $\eps=p-1$. We first evaluate the minimum
at $\delta=k/\ell$ uniformly for $k$ in a compact subinterval of $(0,\infty)$.
The relation $s=\sin(\pi\eps/p)=\pi\eps+O(\eps^2)$ gives
$$
\begin{aligned}
 u&=(1+s^2(\delta^{-2}-1))^{-1/2}=1+O(\eps^2\ell^2),\\
 A&=\frac{su}{\delta}
 =\frac{\pi\eps}{\delta}+O(\eps^2\ell+\eps^3\ell^3)
 =\frac{\pi\eps}{\delta}+O(\eps^2\ell).
\end{aligned}
$$
Thus $Y\le A+s=o(1)$ and $X^p-Y^p\to2$ uniformly. In
\eqref{stationary} we have $Y^{p-1}\le1$ for small $\eps$, whence
$v=O(s)$ and $Y=A+O(s^2)$. The ratio $Y/(\eps\ell)$ is bounded above
and below by positive constants. Therefore $|\log Y|=O(\ell)$ and
$$
 Y^p=Y\exp(\eps\log Y)=A+O(\eps^2\ell^2).
$$
Substitution in \eqref{min}, using $X=2+O(\eps^2\ell^2)$ and
$(1-v^2)^q=1+O(\eps^2)$, now gives
$$
 \frac{\M_{p,s}(u)}{\sqrt2}
 =1+\frac{\eps}2\log2-\frac{\pi\eps}{2\delta}
 +O(\eps^2\ell^2).
$$
On the other hand $\log s=-\ell+\log\pi+O(\eps)$ and $\log c=O(\eps^2)$,
so \eqref{level} yields
$$
 \frac{L_p}{\sqrt2}
 =1+\eps\left(-\ell+\log\pi-\frac12\log2\right)+O(\eps^2\ell^2).
$$
Subtracting and dividing by $\eps$ gives the uniform estimate
\begin{equation}\label{asym}
 \frac{\M_{p,s}(u)-L_p}{\sqrt2\,\eps}
 =\ell+\log(2/\pi)-\frac{\pi}{2\delta}+O(\eps\ell^2).
\end{equation}
At $k=\pi/4$ the right side is negative and at $k=\pi$ it is positive
for all sufficiently small $\eps$. By strict increase in $\delta$, the
unique root satisfies $\pi/4<\delta_*\ell<\pi$. Thus \eqref{asym} applies
at the root itself, giving
$$
 \frac{\pi}{2\delta_*}=\ell+\log(2/\pi)+O(\eps\ell^2).
$$
Since $\pi/(1-\lambda_*)=\pi/(2\delta_*)+\pi/2$, this proves
\eqref{secondasym}. In particular $(1-\lambda_*(p))\ell\to\pi$.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} The author used ChatGPT and Codex to explore proof strategies and assist in
drafting and checking parts of the mathematical arguments. After reviewing and verifying the arguments in
the final manuscript, the author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small

\bibitem{DGZ} Y. Ding, L. Grafakos and K. Zhu, On the norm of the operator
$aI+bH$ on $L^p(\mathbb R)$, Bull. Korean Math. Soc. \textbf{55} (2018),
no. 4, 1209--1219.

\vspace{-0.3cm}
\bibitem{Eriksson} L. Eriksson, The Hollenbeck and Verbitsky conjecture on analytic
and co-analytic projections fails for every $4/3<p<2$, Zenodo record 25160428,
v1 (2026).

\vspace{-0.3cm}
\bibitem{GoelHV} D. Goel, The Hollenbeck--Verbitsky (2010) conjecture is false,
Hexagon: 2612.06409v1 (2026).

\vspace{-0.3cm}
\bibitem{GoelV5} D. Goel, When is the Gohberg--Krupnik (1992) lower bound for
$aI+bH$ sharp? Exactly when $\operatorname{Re}(a\overline b)=0$, for
$1.2336\ldots\le p\le5.2807\ldots$, $p\ne2$, Zenodo record 25533893, v5 (2026).

\vspace{-0.3cm}
\bibitem{GoelExp} D. Goel, When is the Gohberg--Krupnik (1992) lower bound for
$aI+bH$ sharp? Exactly when $\operatorname{Re}(a\overline b)=0$, for
$1.2336\ldots\le p\le5.2807\ldots$, $p\ne2$. An expanded version, with
other miscellanea, Zenodo record 25542782, v5 (2026).

\vspace{-0.3cm}
\bibitem{GK} I. Gohberg and N. Krupnik, \textit{One-Dimensional Linear Singular
Integral Equations}, Vols. I and II, Operator Theory: Advances and Applications,
53 and 54, Basel, Birkh\"auser, 1992.

\vspace{-0.3cm}
\bibitem{HKV} B. Hollenbeck, N.~J. Kalton and I.~E. Verbitsky, Best constants
for some operators associated with the Fourier and Hilbert transforms,
Studia Math. \textbf{157} (2003), no. 3, 237--278.

\vspace{-0.3cm}
\bibitem{HV} B. Hollenbeck and I.~E. Verbitsky, Best constants for the Riesz
projection, J. Funct. Anal. \textbf{175} (2000), no. 2, 370--392.

\vspace{-0.3cm}
\bibitem{HV10} B. Hollenbeck and I.~E. Verbitsky, Best constant inequalities involving
the analytic and co-analytic projection, in \textit{Topics in Operator Theory,
Volume 1: Operators, Matrices and Analytic Functions}, Operator Theory: Advances
and Applications, 202, Birkh\"auser, Basel, 2010, 285--295.

\vspace{-0.3cm}
\bibitem{Jag26} V. Jaguzovi\'c, On Hollenbeck--Verbitsky conjecture for $4/3<p<2$
and reverse Riesz-type inequalities for $2<p<4$, Izv. Ross. Akad. Nauk Ser. Mat.
\textbf{90} (2026), no. 4, 149--165.

\vspace{-0.3cm}
\bibitem{M24} P. Melentijevi\'c, Hollenbeck--Verbitsky conjecture on best constant
inequalities for analytic and co-analytic projections, Math. Ann. \textbf{388}
(2024), no. 4, 4405--4448.

\vspace{-0.3cm}
\bibitem{Wu} D. Wu, The $(p,p)$ norm of $aI+bH$: homogeneous obstacles,
a three-leaf formula, and the critical radius, arXiv: 2612.36272v1.
\end{thebibliography}
\end{document}